\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={A unique stationary law for the couplings and one spin sample in the Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, Gibbs measures, ground states, metastates, log-concavity}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries A unique stationary law for the couplings and\\one spin sample in the Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25126003}}
\begin{document}
\maketitle
\begin{abstract}
Draw the couplings of the zero-field Edwards--Anderson model and then draw one spin configuration from an infinite-volume Gibbs measure that may depend on the couplings. We prove that requiring the joint law to be invariant under lattice translations determines it uniquely. This holds in every dimension, at each temperature including zero, for independent couplings with a common even log-concave density. At zero temperature we impose only that the conditional law given the couplings be supported on ground configurations and that the joint law be stationary. Uniqueness of this kernel leaves open how many spin-flip pairs it charges. For Gaussian couplings, spatial averages of bounded local Lipschitz tests approach their stationary means with mean absolute error bounded by a constant times the inverse square root of the side length. The constant is independent of temperature and the bound allows boundary spins chosen after seeing the disorder. The proof gauges both the sampled spins and the boundary spins to plus and counts the possible boundary assignments.
\end{abstract}

\section{What does stationarity determine?}

A rule for sampling a spin glass may use the entire realization of the couplings. Suppose that translating the couplings translates the resulting probability measure on spin configurations. Could two such rules assign different probabilities to a given local spin pattern at the same couplings? For the class of models below the answer is no, up to a null set of couplings.

Write $J=(J_e)$ for independent nearest-neighbor couplings on $\Z^d$, $d\ge1$, with common even log-concave probability density $p$ on the real line. This includes the Gaussian, Laplace and uniform laws on symmetric intervals. Write $P$ for the product law. Spins $\sigma_x$ take values in $\{-1,1\}$. A joint law of $(J,\sigma)$ is \emph{admissible} at a fixed inverse temperature $0\le\beta<\infty$ if its first marginal is $P$ and, given $J$ and all exterior spins, its conditional probabilities in each finite set $\Lambda$ are proportional to
\begin{equation}\label{eq:spec}
 \exp\{\beta H_\Lambda(J,\sigma)\},\qquad
 H_\Lambda(J,\sigma)=\sum_{e=xy:\, e\cap\Lambda\ne\varnothing}J_e\sigma_x\sigma_y .
\end{equation}
This is the Gibbs specification with no external field. At $\beta=\infty$ keep the marginal $P$ and require that almost surely no finite spin change increases the score in~\eqref{eq:spec} for the set of changed sites. Such configurations are called ground configurations. Stationarity always means invariance under simultaneous translations of $J$ and $\sigma$.

\begin{theorem}\label{th:unique}
At each $\beta\in[0,\infty]$ there exists exactly one stationary admissible law $\nu_\beta$. Its conditional law given $J$ is spin-flip symmetric for $P$-almost every $J$. In particular,
\begin{enumerate}
\item at finite $\beta$, all translation-covariant probability kernels on Gibbs measures have the same barycenter almost surely,
\item at $\beta=\infty$, there is exactly one translation-covariant probability kernel on ground-state pairs, up to almost sure equality.
\end{enumerate}
\end{theorem}

A ground-state pair is $\{\sigma,-\sigma\}$. The second conclusion identifies a probability distribution on pairs. It does not assert concentration on a single pair. In the first conclusion a kernel $\kappa_J$ on Gibbs measures $\Gamma$ has barycenter $\int\Gamma\,\kappa_J(d\Gamma)$. Thus all translation-covariant metastates have the same average state. No covariance under changes of finitely many couplings is required. The theorem allows different distributions on Gibbs measures with the same average and does not establish uniqueness among all Gibbs measures for a fixed $J$.

The distinction matters for spin-glass order. With two independent replicas from the \emph{same} $\Gamma$, the mean squared overlap in a box $\Lambda$, averaged over the choice of $\Gamma$ at fixed $J$, is
\[
 \frac{1}{|\Lambda|^2}\sum_{x,y\in\Lambda}
 \int \Gamma(\sigma_x\sigma_y)^2\,\kappa_J(d\Gamma).
\]
Drawing independently from the barycenter instead replaces the integral by the square of the mean correlation. The theorem fixes that mean. The first experiment adds the corresponding variance under $\kappa_J$ for each pair of sites. We draw no conclusion about the presence or absence of order.

\paragraph{Relation to earlier work.}
Newman and Stein \cite[Sec.~IV]{flip} compare entire metastates constructed with flip-related boundary conditions. For the distinction between a metastate and its average state see Newman, Read and Stein \cite[Sec.~IV]{mas}. Arguin, Newman, Stein and Wehr \cite[Corollary~4.3]{interface} compare metastate averages of a nearest-neighbor spin product in two dimensions. Dario, Harel and Peled \cite[Theorems~2 and~3]{DHP} control boundary effects and prove agreement of translation-covariant Gibbs measures on the observables coupled to the Gaussian disorder in two dimensions. For this model those observables are nearest-neighbor spin products. Here we identify the entire conditional distribution in any dimension by exploiting the symmetry and log-concavity of the couplings. For the distinct questions of periodic metastates in two dimensions and support on a single ground-state pair see Newman and Stein \cite[Theorems~6.3 and~6.4]{ground}.

The proof has two steps. For a fixed exterior, include the bonds crossing the boundary in a change of variables that makes the sample and the exterior all plus. The transformed bonds are dependent, with a log-concave density. This gives concentration with a volume exponent. We then maximize over the exterior at fixed disorder. The logarithm of the number of choices grows only as the surface area. This leaves enough concentration to compare arbitrary stationary laws.

\section{The spatial estimate}

Put $\Lambda_L=\{1,\ldots,L\}^d$ and let $B_L$ be the exterior vertices adjacent to $\Lambda_L$, so $b_L=|B_L|=2dL^{d-1}$. For $\tau\in\{-1,1\}^{B_L}$ let $\mu^\tau_{L,J}$ be the law in~\eqref{eq:spec} with those pins. At zero temperature take the maximizer. Almost surely it is unique simultaneously for all $\tau$ and $L$. Indeed distinct interior configurations at fixed pins differ in an edge product, by connectivity to the pins. Equality of scores would impose a nontrivial linear constraint on couplings with a density. We may define the choice arbitrarily on ties.

Use bounded local tests $f(J,\sigma)$, $|f|\le M$, depending on $q$ edges and on spins in a finite set. At fixed spins assume a Euclidean Lipschitz constant $D$ in the $q$ couplings. Include all endpoints of these edges in the spin set and write $k$ for its resulting size. Fix a cube containing this set and the origin. For translations $\theta_x$ write $f_x=f\circ\theta_x$, with $\theta_x$ moving the observation point to $x$. Let $I_L$ consist of shifts taking the test cube inside $\Lambda_L$, and put
\[
 A_L=\frac1{N_L}\sum_{x\in I_L} f_x,\qquad N_L=|I_L|\sim L^d.
\]
Take $L$ large enough that $N_L>0$. Say $p$ has curvature $\rho>0$ if $e^{\rho u^2/2}p(u)$ is log-concave. The standard Gaussian has curvature one.

\begin{theorem}\label{th:spatial}
There is a constant $C$ depending only on $p,d$ and the test with its cube such that, uniformly in $\beta\in[0,\infty]$,
\begin{equation}\label{eq:error}
 \E_P\max_\tau \mu^\tau_{L,J}\bigl(|A_L-\nu_\beta(f)|\bigr)
 \le C L^{-1/4}.
\end{equation}
If $p$ has positive curvature the bound improves to $C L^{-1/2}$. In that case, with $v=qD^2/\rho+k^2M^2>0$ and $c_L=\E_P\mu^+_{L,J}(A_L)$, for every $u>0$,
\begin{equation}\label{eq:tail}
 \E_P\max_\tau\mu^\tau_{L,J}\{|A_L-c_L|>u\}
 \le 2^{b_L+1}\exp\{-N_L u^2/(2v)\}.
\end{equation}
For each fixed $\beta$ and $f$, for almost every $J$, the averages $A_L$ converge to $\nu_\beta(f)$ almost surely under every infinite-volume Gibbs measure at that $J$. At zero temperature the convergence holds uniformly over all ground configurations at that $J$.
\end{theorem}

Tests with $v=0$ are constant. The maximum inside the expectation allows a boundary chosen as a function of all couplings. The estimate~\eqref{eq:error} also holds for free boxes, with an adjusted constant. Condition on the outermost layer of spins and apply the pinned estimate to the remaining cube. Discarding translates meeting the layer changes the average by $O_f(L^{-1})$. This argument also applies to periodic boxes, evaluating the original tests away from the seam.

\section{One sample at fixed pins}

We first record the concentration estimate we use. The argument is a form of the Pr\'ekopa--Leindler method for uniformly convex potentials \cite{BL}.

\begin{lemma}\label{lem:pl}
Let $a$ be a probability density on an open box, positive and continuous there, with $a(z)e^{\rho\|z\|^2/2}$ log-concave for $\rho>0$. If $h$ is bounded and $R$-Lipschitz then
\[
 \log\E_a \exp\{t(h-\E_a h)\}\le t^2 R^2/(2\rho),\qquad t\in\mathbb R.
\]
\end{lemma}
\begin{proof}
For $0<s<1$ use the integral inequality
\[
 U(x)^s V(y)^{1-s}\le W(sx+(1-s)y)
 \quad\Longrightarrow\quad
 (\textstyle\int U)^s(\textstyle\int V)^{1-s}\le\textstyle\int W
\]
for positive continuous functions on the box. To see this, first restrict to compact subboxes. In one dimension normalize $U,V$ to integral one, scaling $W$ accordingly. Match their cumulative probabilities by an increasing map $T$, so $V(T)T'=U$. Substitute $z=sx+(1-s)T(x)$ in the last integral and use $s+(1-s)T'\ge (T')^{1-s}$ to bound it below by $\int U$. Integrate out one coordinate at a time and exhaust the open box.

Use $U=a e^{th}$ and $V=a$. At $z=sx+(1-s)y$ the curvature contributes a factor at most $\exp\{-\rho s(1-s)\|x-y\|^2/2\}$ relative to $a(z)$. The change from $sth(z)$ to $sth(x)$ costs at most $s(1-s)|t|R\|x-y\|$ in the exponent. Completing the square gives the hypothesis with
\[
 W(z)=a(z)\exp\{sth(z)+s(1-s)t^2R^2/(2\rho)\}.
\]
Take logarithms in the integral conclusion, divide by $s$ and let $s$ decrease to zero.
\end{proof}

Fix $\tau$ and draw the disorder first, followed by one spin sample in $\Lambda_L$. Extend it by the pins to $B_L$. On every edge meeting the box make the change
\[
 K_{xy}=J_{xy}\sigma_x\sigma_y.
\]
For each fixed sample this preserves the product density. In the partition function, multiplying each summation spin by the corresponding sampled spin, including the pins in the change of boundary, gives $Z^\tau_L(J)=Z^+_L(K)$. Thus at finite $\beta$ the interior spins are independent fair signs, independent of the vector $K$, whose density is
\begin{equation}\label{eq:gauge}
 a(K)=2^{|\Lambda_L|}\,\frac{\exp(\beta\sum_e K_e)}{Z^+_L(K)}
                 \prod_e p(K_e).
\end{equation}
The product and sum range over all edges meeting $\Lambda_L$. The reciprocal partition function in this change of measure occurs also in correlated spin-glass disorder \cite[Sec.~II A]{nish}. For conditional log-concavity see Boursier and Mourrat \cite[Sec.~5]{BM} in a mean-field setting. For the finite-graph Gaussian density and a concentration estimate for linear combinations of $K_e$ see \cite[Sec.~3.2]{cuts} and \cite[Theorem~5]{linear}, respectively.

Two features of~\eqref{eq:gauge} are useful. First, the joint law on interior spins and internal $J$ is the same for every deterministic $\tau$, since $J_{xy}=K_{xy}\sigma_x\sigma_y$ internally. Second, $\log Z^+_L$ is convex as a log-sum of exponentials of linear forms. Thus $a$ inherits the curvature of $p$, with no loss as $\beta$ increases. For densities with finite support endpoints use the interior of the support, ignoring null sets.

Suppose $p$ has curvature $\rho>0$. With deterministic real weights $w_x$ let $F=\sum_{x\in I_L} w_x f_x$. Under the joint draw at fixed pins,
\begin{equation}\label{eq:mgf}
 \log\E\exp\{t(F-\E F)\}\le \tfrac12 t^2 v\sum_x w_x^2 .
\end{equation}
Indeed, given the sampled spins, the change in $F$ when $K$ changes by $\delta$ is bounded by
\[
 D\sum_x |w_x|\,\|\delta_{E_x}\|
 \le D\|w\|_2\sqrt q\,\|\delta\|_2,
\]
where $E_x$ is the translated edge list and every edge occurs at most $q$ times. Apply Lemma~\ref{lem:pl}. It remains to control the conditional mean over $K$ as a function of the signs. Changing sign $i$ affects this mean by at most $r_i=2M\sum_{x:\,i\in S_x}|w_x|$, where $S_x$ is the translated spin set including endpoints. Cauchy--Schwarz gives $\sum_i r_i^2\le 4M^2 k^2\|w\|_2^2$. Reveal the independent signs one at a time. Each increment of the conditional mean martingale has conditional range of length at most $r_i$ and contributes at most $t^2 r_i^2/8$ to the log moment bound. Indeed the second derivative of the conditional log moment function is a tilted variance bounded by $r_i^2/4$. Combining the two bounds proves~\eqref{eq:mgf}.

All assertions about the interior law and~\eqref{eq:mgf} pass to $\beta=\infty$ by bounded convergence using uniqueness of the pinned maximizer. At equal weights $1/N_L$ the center is $c_L$ for every assignment. Chernoff's inequality and summing over the $2^{b_L}$ assignments give~\eqref{eq:tail}.

\section{From pinned boxes to stationary laws}

Here we allow an arbitrary even log-concave density $p$. We prove the bound in~\eqref{eq:error} first with a deterministic center $m_L$ in place of $\nu_\beta(f)$. In the positive curvature case take $m_L=c_L$. For the general case set
\[
 p_\epsilon(u)=p(u)e^{-\epsilon u^2/2}/z_\epsilon,\qquad
 z_\epsilon=\int p(u)e^{-\epsilon u^2/2}\,du,\qquad 0<\epsilon\le1.
\]
Use as $m_L$ the pinned mean under this density at the given $\beta$, choosing $\epsilon$ below. The cost of changing the disorder law is small. If $X$ has density $p$, its fourth moment is finite since an integrable log-concave density has at least exponential tail decay. Indeed beyond a point where the density has dropped, the secant slope of its logarithm gives an exponential upper bound on that tail. The relative entropy satisfies
\begin{equation}\label{eq:kl}
 D_{\rm KL}(p\Vert p_\epsilon)=\log z_\epsilon+\epsilon\E X^2/2
 \le \epsilon^2\E X^4/8
\end{equation}
by $\log z\le z-1$ and $e^{-t}\le 1-t+t^2/2$ for $t\ge0$.

Write $P_L$ for the original product law on edges meeting $\Lambda_L$ and $Q_L$ for the product law used in defining $m_L$. Put $Y(J)=\max_\tau\mu^\tau_{L,J}(|A_L-m_L|)$. For $t>0$, Jensen's inequality under each spin law, then~\eqref{eq:mgf} under $Q_L$, give
\[
 \E_{Q_L}e^{tY}
 \le \sum_{\tau,\,s=\pm1}\E_{Q_L}\mu^\tau_{L,J}
       \bigl(e^{st(A_L-m_L)}\bigr)
 \le 2^{b_L+1}e^{t^2 v_Q/(2N_L)},
\]
where $v_Q$ uses the curvature of the reference density. The spin kernel at fixed $J$ is unchanged. Applying Jensen's inequality under $P_L$ to $e^{tY}dQ_L/dP_L$ and optimizing $t$ yields
\begin{equation}\label{eq:center}
 \E_{P_L}Y\le
 \sqrt{\frac{2v_Q}{N_L}
 \left((b_L+1)\log 2+D_{\rm KL}(P_L\Vert Q_L)\right)} .
\end{equation}
When $Q_L=P_L$ this is $O(L^{-1/2})$. Otherwise $v_Q=O(1/\epsilon)$ and the entropy is $O(L^d\epsilon^2)$ by additivity and~\eqref{eq:kl}. Choosing $\epsilon=L^{-1/2}$ gives $O(L^{-1/4})$.

\paragraph{Existence.}
Draw independent couplings on periodic tori with side tending to infinity, then sample from the Gibbs law there, using the uniform law on maximizing configurations at zero temperature. Extend both fields periodically to the lattice. These stationary laws are tight in the countable product space, by marginal tightness and a union bound with summable errors. In any weak subsequential limit the couplings have law $P$, since each fixed finite list eventually sees distinct edges. At finite $\beta$ the conditional identities in~\eqref{eq:spec}, tested against bounded continuous cylinders of the disorder and exterior spins, hold on all sufficiently large tori for each fixed test and set. They pass to the limit by continuity and determine the conditional probabilities. At zero temperature the inequalities for each finite change are closed conditions, eventually of probability one. Intersect over the countably many changes. This proves existence in both cases.

\paragraph{Identification.}
Let $\nu$ be any stationary admissible law. Conditioning on $J$ and the exterior gives
\[
 |\nu(f)-m_L|=|\nu(A_L)-m_L|\le \nu(|A_L-m_L|)\le \E_{P_L}Y .
\]
At zero temperature the last step uses that every ground configuration restricts to the unique maximizer at its own pins, off a single null set. The right side tends to zero, so all such laws agree on all bounded local Lipschitz tests. These determine the joint distribution by the finite-dimensional marginals. Replacing $m_L$ by this common mean costs at most another $\E_{P_L}Y$, proving~\eqref{eq:error}.

Disintegration over $P$ gives a translation-covariant kernel, since there are only countably many translations. Its global spin flip gives another stationary admissible law, hence the same kernel almost surely. At finite $\beta$ averaging Gibbs measures preserves the conditional identities at fixed $J$, so the barycenter of each covariant kernel in Theorem~\ref{th:unique} gives this disintegration. At zero temperature project the disintegration onto pairs. Conversely, any covariant kernel on ground-state pairs lifts to a stationary admissible law by giving equal probability to the two orientations of the selected pair. This proves Theorem~\ref{th:unique}.

\paragraph{Typical disorder.}
Use $L_j=j^8$ in~\eqref{eq:error}. For $P$-almost every $J$ the sum over $j$ of the maxima on the left is finite. Fix such a $J$, excluding also ties. Under \emph{any} Gibbs measure there, conditioning on the exterior bounds the mean absolute errors by this summable sequence. The errors therefore tend to zero almost surely under that measure. For ground configurations the same sequence bounds the errors pointwise for every choice. Between $L_j$ and $L_{j+1}$ the nested anchor sets differ by a vanishing fraction of their sizes. Boundedness of $f$ fills all intervening lengths and completes the proof of Theorem~\ref{th:spatial}.

\section{Mixing of the joint law}

When $p$ has positive curvature the joint law has a further property. The estimate~\eqref{eq:mgf} holds under $\nu_\beta$ for \emph{every} finitely supported system of real weights on $\Z^d$, centered at $\nu_\beta(f)\sum_x w_x$. Indeed on a sufficiently large torus the gauge calculation applies with no pins, with exactly the same multiplicity bounds for the supports of these translates. At zero temperature take the limit of finite-temperature laws on that torus. The bound then passes to the stationary limit just constructed.

Expanding at $t=0$ gives $\Var_{\nu_\beta}(\sum_x w_x f_x)\le v\sum_x w_x^2$. Thus for every real square-integrable $g$,
\begin{equation}\label{eq:mix}
 \sum_{x\in\Z^d}|\Cov_{\nu_\beta}(g,f_x)|^2\le v\Var_{\nu_\beta}(g).
\end{equation}
Indeed apply Cauchy--Schwarz to the covariance with the weighted sum and take the supremum over finitely supported unit vectors. It follows that the covariance goes to zero as $x$ goes to infinity. By density of bounded local Lipschitz tests in $L^2(\nu_\beta)$ and stationarity, this decay holds for any two square-integrable observables. This mixing statement concerns translations of the joint field. It leaves the behavior of two replicas with identical couplings undetermined.


\begin{thebibliography}{10}
\small\raggedright\setlength{\itemsep}{3pt}
\bibitem{interface} L.-P. Arguin, C. M. Newman, D. L. Stein and J. Wehr. Fluctuation bounds for interface free energies in spin glasses. \arxiv{1403.1208v1}.
\bibitem{BL} S. G. Bobkov and M. Ledoux. From Brunn--Minkowski to Brascamp--Lieb and to logarithmic Sobolev inequalities. \DOI{10.1007/PL00001645}.
\bibitem{BM} J. Boursier and J.-C. Mourrat. Free energy of non-convex multi-species Ising spin glasses with external fields. \arxiv{2610.18350v1}.
\bibitem{DHP} P. Dario, M. Harel and R. Peled. Quantitative disorder effects in low-dimensional spin systems. \DOI{10.1007/s00220-024-05081-9}.
\bibitem{mas} C. M. Newman, N. Read and D. L. Stein. Metastates and replica symmetry breaking. \arxiv{2204.10345v1}.
\bibitem{flip} C. M. Newman and D. L. Stein. Simplicity of state and overlap structure in finite-volume realistic spin glasses. \arxiv{cond-mat/9711010v1}.
\bibitem{ground} C. M. Newman and D. L. Stein. Ground state excitations and energy fluctuations in short-range spin glasses. \arxiv{2510.27507v2}.
\bibitem{nish} H. Nishimori. Anomalous distribution of magnetization in an Ising spin glass with correlated disorder. \DOI{10.1103/PhysRevE.110.064108}.
\bibitem{cuts} Y. R. Pei. Information across two boundaries in a Gaussian spin glass. \DOI{10.5281/zenodo.25123490}.
\bibitem{linear} Y. R. Pei. A three-replica bound for predicting overlaps in Gaussian spin glasses. \DOI{10.5281/zenodo.25124289}.
\end{thebibliography}
\end{document}